\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amsthm}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\usepackage{txfonts}}
\usepackage{graphicx,booktabs,array}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{enumitem}
\setlist{nosep,leftmargin=*}
\hypersetup{pdftitle={Finite capacity and resource-dependent particle-number advantage in fermionic quantum backflow},pdfauthor={Mark Gladden},pdfsubject={C112 / CXS61-05f, research manuscript}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\ran}{\operatorname{ran}}

\newcommand{\diag}{\operatorname{diag}}

\newcommand{\calH}{\mathcal H}
\newcommand{\calV}{\mathcal V}
\newcommand{\bflow}{\mathcal B}
\newcommand{\CF}{C_{\mathrm F}}
\newcommand{\cbm}{c_{\mathrm{BM}}}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}

\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\ind}{\mathbf 1}
\title{Finite capacity and resource-dependent particle-number\\advantage in fermionic quantum backflow}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{4 November 2026}
\begin{document}
\twocolumn[\maketitle
\begin{abstract}
Quantum backflow allows positive-momentum particles to increase the population of the negative half-line. We ask whether its total additive amount remains bounded as more fermions are occupied, and whether a second fermion helps under a common preparation budget. For free, spin-polarized fermions in one spatial channel and one time interval, we prove that the positive part of the ordinary backflow operator is trace class, although the operator itself is not compact. The resulting capacity lies between $0.038609879$ and $0.038743418$. Every nondegenerate bounded positive-momentum band nevertheless supports infinitely many positive modes, so no finite particle number saturates the capacity. With dimensionless moment cost $H=12u^2+q^2/12$, a single particle outperforms every feasible fixed higher particle number throughout $10\le R\le30$. At the same mean cost cap $R=204$, an explicit finite-moment two-orbital Slater state instead beats every one-particle state by more than $2.9073\times10^{-6}$ and achieves more than $99.8497\%$ of the all-sector optimum. A separate penalized-operator result identifies an exact two-particle optimum at its own, bounded but not determined, cost. These continuum statements combine analytic operator and infinite-tail estimates with outward exact-arithmetic certificates.
\end{abstract}
\vspace{0.6em}
\begin{center}\footnotesize One spatial channel; one observation interval; total additive count, not a crossing-event probability.\end{center}
\vspace{0.6em}]
\section{Introduction}
A free particle with positive momentum can transfer probability towards the negative half-line over a finite interval. Bracken and Melloy formulated the maximum transfer as a spectral problem and identified its independence of mass, interval length, and Planck's constant~\cite{BrackenMelloy1994}. Eveson, Fewster, and Verch developed related quantum inequalities and numerical bounds~\cite{Eveson2005}. Penz, Gr\"ubl, Kreidl, and Wagner proved that the backflow operator is noncompact and left open whether its positive spectral supremum is an eigenvalue~\cite{Penz2006}. This distinction between a continuum operator and a finite numerical approximation is central here.

For spin-polarized fermions, a one-body observable depends on a one-body density matrix whose occupations cannot exceed one~\cite{Coleman1963}. Without a preparation constraint, successive particles can occupy successive positive backflow modes. But the Pauli principle alone does not say whether the sum of their contributions converges. With a common preparation budget, it also does not say whether spending part of that budget on a second, orthogonal orbital is beneficial. These are the two questions of this paper.

Our first result is that the positive spectrum is infinite but summable. The positive part of the ordinary backflow operator is trace class, and its trace is the total fermionic capacity for one observation interval. In particular, the positive spectral supremum is attained. The contribution at issue here is the stronger summability statement, not merely the existence of a maximizing mode. More strongly, every bounded positive-momentum band of nonzero width supports infinitely many positive modes. Finite capacity therefore does not mean that only finitely many orbitals can contribute.

Our second result compares particle numbers at the \emph{same total moment cost}. A single particle is better throughout a certified low-budget interval, whereas a specified two-particle Slater state is better at a larger finite budget. We distinguish fixed particle-number optima from an all-sector optimum that also permits vacuum and mixtures of sectors. The conclusion concerns total additive transfer, not transfer per particle.

The closest many-particle antecedents use two different settings. Barbier studies probabilities of spatial events involving several particles on the line~\cite{Barbier2020}. Barbier and Goussev study additive integrated current for two identical particles on a ring~\cite{BarbierGoussev2025}. The latter observable is particularly close to ours, but their geometry and optimization constraints differ. We retain free motion on the line and impose a shared kinetic/localization cost. Our sector comparison is not a contradiction of either result, and is not an at-least-one-particle crossing probability.

The summability proof uses another established connection. Trillo, Le, and Navascu\'es relate transportation advantages and backflow through metaplectic transformations~\cite{Trillo2023}. Tsirelson's three-angle protocol~\cite{Tsirelson2006}, its development by Zaw, Aw, Lasmar, and Scarani~\cite{Zaw2022}, and the equivalences and bounds of Zaw and Scarani~\cite{ZawScarani2025} supply an oscillator representation. Paterek and Goussev study the closely related corrected observable for arbitrary momentum distributions~\cite{PaterekGoussev2026}. The known polynomial Hilbert--Schmidt estimates do not by themselves bound the positive trace. We use these formulations to exhibit the stronger trace-class cancellation; neither the corrected observable nor the precession representation is introduced here. The ordinary positive-momentum problem is recovered by its specific physical compression, not by substituting the corrected capacity for it.

Section~\ref{sec:model} defines the observable and resource convention. Section~\ref{sec:capacity} establishes finite capacity without finite saturation. Section~\ref{sec:resources} gives the matched-resource comparison and its physical witness, followed by the occupation results that explain the role of penalization. Section~\ref{sec:certification} connects the continuum bounds to the numerical certificates. Proofs and a claim-oriented certificate register follow in the appendices.

\section{Observable and moment resources}\label{sec:model}
\subsection{One interval on the free line}
Let $X,P$ be the full-line canonical operators, $[X,P]=i\hbar$, and let the dynamics be generated by $P^2/(2m)$. Fix an interval of duration $T>0$, centered at zero. In the Heisenberg picture put
\begin{equation}
 \Pi_L(t)=\ind_{(-\infty,0)}(X+tP/m),\qquad
 E_\pm=\ind_{\{\pm P>0\}}.
\end{equation}
For positive-momentum states the ordinary observable is
\begin{equation}
 B_T=E_+\bigl[\Pi_L(T/2)-\Pi_L(-T/2)\bigr]E_+.
\end{equation}
We also use the corrected full-line observable
\begin{equation}\label{eq:Omega}
 \Omega_T=\Pi_L(T/2)-\Pi_L(-T/2)-E_-.
\end{equation}
The subtraction removes the initial negative-momentum population from the increase of left-half-line population. This is the generalized/corrected comparison studied in the transportation and realistic-wave-packet literature~\cite{Trillo2023,PaterekGoussev2026}. On the positive-momentum subspace, $B_T=E_+\Omega_TE_+$.

For an $N$-fermion state, the one-body density $\gamma$ satisfies $0\le\gamma\le I$ and $\Tr\gamma=N$. The observable of interest is
\begin{equation}\label{eq:additive}
 \bflow_N=\Tr(B_T\gamma).
\end{equation}
It is the difference of expected particle numbers on the left, not the probability that a named particle crosses or that any/all particles do so. The endpoint expectations refer to undisturbed evolution and can be estimated on separately prepared ensembles, as in the endpoint-probability measurement discussion of Ref.~\cite{Yearsley2012}. No sequential-measurement or trajectory theorem is asserted. Spin polarization and one spatial channel are material assumptions: extra independent internal channels would permit additional occupations.

Use the standard dimensionless momentum and position variables
\begin{equation}\label{eq:scale}
 u=p\sqrt{\frac{T}{4m\hbar}},\qquad
 q=x\sqrt{\frac{4m}{\hbar T}},\qquad [q,u]=i.
\end{equation}
The unitarily equivalent ordinary operator $B$ on $\calH=L^2(0,\infty;\C)$ has kernel
\begin{equation}\label{eq:Bkernel}
 B(u,v)=-\frac{\sin(u^2-v^2)}{\pi(u-v)},\qquad B(u,u)=-\frac{2u}{\pi}.
\end{equation}
Its bounded-operator meaning comes from the projection difference, not absolute integrability of this kernel on the full plane. In particular, $-I\le B\le I$. We use $\Omega$ for the corresponding dimensionless corrected operator.

\subsection{A common additive moment budget}
A momentum moment limits kinetic energy; a position moment limits spatial spread relative to the dividing point $x=0$. We combine them at the midpoint of the observation interval. The resource-constrained results use the form domain
\begin{equation}\label{eq:formdomain}
 \calV=H^1_0(0,\infty)\cap\{f:uf\in L^2(0,\infty)\}
\end{equation}
and the forms
\begin{equation}\label{eq:resource}
 \begin{gathered}
 E(f)=\int_0^\infty u^2|f|^2du,\quad Q(f)=\int_0^\infty|f'|^2du,\\
 H=12u^2+q^2/12.
 \end{gathered}
\end{equation}
Here $Q$ is the full-line position second moment of the \emph{zero extension} of $f$. The zero boundary trace is necessary for that extension to have a square-integrable weak derivative. This does not define a self-adjoint first derivative on the half-line. The self-adjoint operator $H$ is associated with the closed form $12E+Q/12$; it is a preparation cost, not a harmonic trap in the free dynamics. Its eigenvalues are $h_j=4j+3$, $j\ge0$.

For a many-particle density, write $E=\Tr(u^2\gamma)$ and $Q=\Tr(q^2\gamma)$ for the corresponding sums. In physical units the cost is
\begin{equation}\label{eq:physicalcost}
 \Tr(H\gamma)=\frac{6T}{\hbar}\,\mathcal E_{\rm kin}
                 +\frac{m}{3\hbar T}\,\mathcal X_2(0),
\end{equation}
where $\mathcal E_{\rm kin}$ is total kinetic energy and $\mathcal X_2(0)$ is the sum of position second moments at the midpoint. These are uncentered moments, not necessarily variances. Thus the budget is a specified energy/spread tradeoff, not a measure of preparation complexity.

For any positive density, traces of positive unbounded forms mean their monotone nonnegative form traces. Define
\begin{align}
 C_N(R)&=\max\bigl\{\Tr(B\gamma):0\le\gamma\le I,\nonumber\\
 &\hspace{5em}\Tr\gamma=N,\ \Tr(H\gamma)\le R\bigr\},\label{eq:CN}\\
 F(R)&=\max\bigl\{\Tr(B\gamma):0\le\gamma\le I,\nonumber\\
 &\hspace{9em}\Tr(H\gamma)\le R\bigr\}.\label{eq:F}
\end{align}
The maxima exist on nonempty feasible sets (Appendix~\ref{app:geometry}). In $C_N$, every preparation has $N$ particles; mixed states within that sector are allowed. In $F$, vacuum and mixtures of particle-number sectors are allowed. In both definitions the cost is an \emph{ensemble mean}. An individual component of a mixture need not satisfy the same cap. The explicit two-particle witness below is a single Slater state and does satisfy the cap by itself.

The smallest fixed-$N$ cost is
\begin{equation}\label{eq:feasible}
 S_N=\sum_{j=0}^{N-1}(4j+3)=N(2N+1).
\end{equation}
Thus $C_2$ becomes feasible at $R=10$ and $C_3$ at $R=21$. These are feasibility thresholds, not thresholds for positive backflow. The choice of weight $12$ is fixed throughout; it has not been optimized over all weightings or selected from a prescribed experimental budget.

\section{Finite capacity without finite saturation}\label{sec:capacity}
Write $A_+$ for the positive part of a self-adjoint operator $A$, and write $\lambda_j^+(A)$ for its strictly positive eigenvalues in nonincreasing order, with multiplicity. For a bounded-above operator with compact resolvent, $\lambda_j(A)$ will instead list all eigenvalues from the top, including negative ones.

\begin{theorem}[Capacity and positive modes]\label{thm:capacity}
For the one-channel, one-interval operators above, $\Omega_+$ and $B_+$ are trace class. Both operators have infinitely many strictly positive eigenvalues. Consequently,
\begin{align}
 \sup_{\substack{0\le\gamma\le I\\\Tr\gamma=N}}\Tr(B\gamma)
   &=\sum_{j=1}^N\lambda_j^+(B),\label{eq:filling}\\
 \CF^+&:=\sup_{N<\infty}\sum_{j=1}^N\lambda_j^+(B)
       =\Tr B_+<\infty.\label{eq:capacity}
\end{align}
The analogous corrected capacity is $\CF=\Tr\Omega_+<\infty$. Every fixed-$N$ unrestricted optimum is attained by filling the leading $N$ positive modes, but neither capacity is attained at any finite particle number or by a density of finite mean particle number.
\end{theorem}

The filling formula is the standard fermionic variational principle~\cite{Coleman1963}; the substantive spectral requirements here are trace-class positivity and the infinite positive ladder. The distinction is important: a finite sum of squared positive eigenvalues does not imply a finite sum of the eigenvalues themselves. The trace-class argument supplies precisely this stronger control. In the known three-angle representation $\Omega\simeq3Q_3-2I$, the off-diagonal Hermite blocks differ from unitary blocks by trace-class operators. Their apparent order-$j^{-1}$ diagonal errors cancel through a trace-class commutator. A nonpositive reference operator then bounds the positive trace (Appendix~\ref{app:trace}). Compression to the actual positive-momentum projection gives $\Tr B_+\le\Tr\Omega_+$ by a variational argument; positive-part operator monotonicity is not used.

As a result, the unrestricted optimum increases strictly with every additional fermion, but the increments tend to zero and have a finite sum. The infinite ladder has a stronger local form.
\begin{proposition}[Every bounded band]\label{prop:band}
Let $I=(a,b)$ with $0\le a<b<\infty$. The compression $B_I$ to $L^2(I)$ is injective and trace class, with infinitely many positive and infinitely many negative eigenvalues.
\end{proposition}
A two-component truncated Fourier transform factors $B_I$ through an exchange form with infinitely many directions of either sign. An entire-function argument makes the transform's range dense, transferring each finite definite subspace to the backflow form (Appendix~\ref{app:band}). Smooth compactly supported approximations preserve any finite collection of strict positive directions. Hence positive finite-$N$ states may be chosen with finite kinetic and position moments, but this argument gives no cost bound uniform in $N$ or in approximation accuracy.

\subsection{Certified numerical scale}
The continuum enclosures, rounded outwards here, are
\begin{align}
 0.038609879\le\CF^+&\le0.038743418,\label{eq:capacitynumbers}\\
 0.038449968\le\cbm=\lambda_1(B)&\le0.038570735.\label{eq:singlebounds}
\end{align}
The lower capacity endpoint uses three occupied orbitals; it is not a resource-constrained optimum. In particular, its position moment is not certified. A separate spatially regular two-orbital witness gives
\begin{equation}\label{eq:unrestrictedtwo}
 \bflow_2\ge0.038572944>0.038570735,
\end{equation}
with the separate moment bounds
\begin{align*}
 E&\le420.103511,\\
 Q&\le7448.520170.
\end{align*} Thus an explicit finite-moment pair beats every unrestricted single-particle state in total count, albeit at much greater cost than the matched-resource example below. These are different comparisons.

The upper endpoint in~\eqref{eq:capacitynumbers} retains a finite part of the negative background, applies the physical half-line projection, bounds omitted output Grams, and checks a positive-semidefinite majorant with outward arithmetic (Appendix~\ref{app:comparator}). No truncated physical spectrum is assumed complete. The capacity interval has width about $1.34\times10^{-4}$; the displayed digits describe bounds, not that many determined digits of the unknown capacity. Appendix~\ref{app:register} preserves the exact reported endpoints. Even the upper capacity bound is less than one percent above the lower single-particle bound, so the total gain from additional fermions is small in absolute scale. The tighter corrected-capacity enclosure and the fixed-band asymptotics are preserved separately rather than made competing numerical targets of this paper.

\section{Matched-resource comparison}\label{sec:resources}
The resource constraint changes the filling problem: a second fermion must occupy an orthogonal orbital while sharing the same total kinetic/localization budget. We first state the resulting reversal, then describe its witness and the associated occupation regimes.

\subsection{A reversal of the fixed-sector ordering}
\begin{theorem}[Matched-resource reversal]\label{thm:reversal}
For the cost and mean-budget convention in~\eqref{eq:resource}--\eqref{eq:F},
\begin{equation}\label{eq:lowgap}
 \begin{gathered}
 C_1(R)-C_2(R)\ge2.3249\times10^{-5}>0,\\
 10\le R\le30.
 \end{gathered}
\end{equation}
The same lower gap holds with any feasible fixed $N\ge2$ in place of two. At $R=204$,
\begin{align}
 C_2(204)&\ge0.037954516798,\label{eq:C2high}\\
 C_1(204)&\le0.037951609467,\label{eq:C1high}\\
 F(204)&\le0.038011646546.\label{eq:Fhigh}
\end{align}
Consequently the certified two-particle advantage at that common cap is more than $2.9073\times10^{-6}$, and the specified pair achieves more than $99.8497\%$ of $F(204)$. At least one $R_\times\in(30,204)$ satisfies $C_1(R_\times)=C_2(R_\times)$.
\end{theorem}

On $[10,30]$, the higher feasible sectors are $N=2$ and, for $R\ge21$, $N=3$. The endpoints in this section are rounded outwards; the exact reported decimals and the stronger unrounded gap are retained in Appendices~\ref{app:spectral} and~\ref{app:register}. The last statement uses continuity of each fixed-sector value on the interior of its feasible interval. It does not locate the first crossing, prove uniqueness, establish monotonicity of $C_2-C_1$, or show a nonanalytic phase transition. The pair in~\eqref{eq:C2high} does not beat the unrestricted one-particle optimum: it beats every one-particle state under the \emph{same resource cap}. Its absolute backflow is lower than that of~\eqref{eq:unrestrictedtwo}.

The low-budget statement is not a sampled observation. One-particle lower bounds at costs $6,12,20,25,30$ give feasible affine lower chords by mixing states within the one-particle sector. The pointwise minimum of four global affine upper bounds gives an upper bound $U_2$ for $C_2$. Exact rational evaluation at every breakpoint proves~\eqref{eq:lowgap}. The upper inequalities cover arbitrary complex states, not only the real trial family. Fixed-$N$ Slater optimizers exist by the expectation-constrained extreme-point argument in Appendix~\ref{app:geometry}; the explicit intermediate lower chords themselves are mixtures, not newly specified pure orbitals.

\begin{table*}[t]
\centering\small
\caption{Certified feasible values and all-sector upper bounds for the same cost $H=12u^2+q^2/12$. Each lower value is from one specified pure Slater state, with the indicated number of occupied orbitals. Upper bounds cover all complex Pauli densities under a mean budget, including number-sector mixtures. Values are rounded outwards; ratios use the full certified endpoints in Appendix~\ref{app:register}. Neither column is an exact optimum.}
\label{tab:resources}
\begin{tabular}{rcrrc}
\toprule
Budget $R$ & Occupied orbitals & Feasible backflow lower & $F(R)$ upper & Guaranteed fraction\\
\midrule
12  & 1 & 0.030283990 & 0.030306730 & $>99.9249\%$\\
20  & 1 & 0.033415952 & 0.033435611 & $>99.9412\%$\\
25  & 1 & 0.034382031 & 0.034406884 & $>99.9277\%$\\
30  & 1 & 0.035035620 & 0.035051833 & $>99.9537\%$\\
204 & 2 & 0.037954516 & 0.038011647 & $>99.8497\%$\\
\bottomrule
\end{tabular}
\end{table*}

The one-particle states in Table~\ref{tab:resources} nearly attain $F$ at the four smaller caps. Nevertheless, $C_1>C_N$ for each feasible fixed $N\ge2$ does not prove $F=C_1$: mixtures of sectors with different component costs are a distinct admissible resource.

\begin{figure}[tb]
\centering
\includegraphics[width=\columnwidth]{figures/low_budget_bounds.pdf}
\caption{Certified low-budget separation. The plotted quantity is $L(R)-U_2(R)$, where $L$ is a feasible one-particle lower bound and $U_2$ is the minimum of four fixed-two-particle upper bounds. Hence it is a lower bound on $C_1-C_2$, not the unknown difference itself. The vertical scale is logarithmic. Exact affine-piece comparisons, not the plotted samples, prove positivity on the whole interval; the minimum is at $R=30$ (Appendix~\ref{app:spectral}).}
\label{fig:lowbudget}
\end{figure}

\begin{figure}[tb]
\centering
\includegraphics[width=\columnwidth]{figures/R204_bounds.pdf}
\caption{The decisive comparison at $R=204$, on a magnified scale. Coordinates are offsets from the certified one-particle upper bound $U_1=0.037951609466915778$. Left and right arrows denote upper and lower bounds, respectively; neither point denotes a known optimum. Their separation is more than $2.9073\times10^{-6}$. The separate all-sector bound is $F(204)\le0.038011646546$, outside this magnified axis. No crossover location is inferred.}
\label{fig:highbudget}
\end{figure}

\subsection{A spatially regular two-orbital witness}
The high-budget state is specified by two finite real coefficient columns $F_0=(f_1,f_2)$ in the odd-oscillator basis of Appendix~\ref{app:action}. Their exact Gram matrix $G=F_0^*F_0$ is positive definite. The physical orthonormal orbitals are the columns of $W=F_0G^{-1/2}$, and
\begin{equation}
 \Psi_2(u_1,u_2)=\frac{W_1(u_1)W_2(u_2)-W_2(u_1)W_1(u_2)}{\sqrt2}.
\end{equation}
The first column has support in the first $131072$ basis functions, the second in the first $32768$. There are only \emph{two particles}. The integer cap $204$ is a convenient certified comparison point, not a distinguished threshold. The exact witness arrays and their normalization prescription are supplied; no displayed rounded eigenvector is used.

For this state the certificate gives
\begin{align}
 \Tr(HWW^*)&\le203.385268<204,\nonumber\\
 E&\le11.439895,\label{eq:twomoments}\\
 Q(0)&\le793.278436.\nonumber
\end{align}
All basis functions vanish at $u=0$, so their zero extensions lie in $H^1(\R)$. Real midpoint orbitals have zero symmetrized $q$--$u$ covariance. With normalized time $\tau=2t/T\in[-1,1]$, free propagation gives
\begin{equation}
 Q(\tau)=Q(0)+4\tau^2 E
 \le839.038013.\label{eq:windowmoment}
\end{equation}
The window bound uses the unrounded moment certificates. These are sums of uncentered second moments, which bound but need not equal variances. The state need not have compact spatial support, an $H^2$ zero extension, or an economical preparation procedure. In physical units, total kinetic energy is $(2\hbar/T)E$, and the position second-moment sum is $(\hbar T/(4m))Q$.

\subsection{The first all-sector occupation}
The compact operator $H^{-1/2}BH^{-1/2}$ governs the best backflow per unit cost. Its largest eigenvalue $\rho$ is simple, with the outward enclosure
\begin{equation}\label{eq:rho}
 0.0036415197\le\rho\le0.0036429539.
\end{equation}
Let $f_{\mathrm{sat}}$ be its normalized physical orbital, and $R_{\mathrm{sat}}=\ip{f_{\mathrm{sat}}}{Hf_{\mathrm{sat}}}$. Then
\begin{gather}
 5.7318877101\le R_{\mathrm{sat}}
       \le6.2092139168,\label{eq:Rsat}\\
 F(R)=\rho R\quad(0\le R\le R_{\mathrm{sat}}),\qquad
 F(R)<\rho R\quad(R>R_{\mathrm{sat}}).\label{eq:linear}
\end{gather}
Below saturation the optimizer is a vacuum/one-particle mixture. Equality in the form inequality $B\le\rho H$ requires support on the single efficient mode; its occupation cannot exceed one. This establishes the first linear branch, not the optimum beyond it. The two-particle-feasible budgets considered above all lie beyond this branch. Appendix~\ref{app:spectral} records the spectral-gap argument and its numerical dependencies.

\subsection{Exactly two positive penalized modes}
Penalization assigns an orbital its backflow contribution minus $\mu$ times its cost. A positive penalized eigenvalue makes that orbital worth occupying in the unconstrained Pauli filling problem. The following certificate proves that exactly two such modes exist at one specified penalty; it does not identify the budget-$204$ optimizer.
\begin{theorem}[A two-mode penalized regime]\label{thm:twomode}
There is a specified exact dyadic $\mu>0$ (Appendix~\ref{app:register}), with $\mu<0.000003001853924639$, for which $A=B-\mu H$ satisfies
\begin{align}
 \lambda_2(A)&\ge2.5469\times10^{-5}>0,\label{eq:A2}\\
 \lambda_3(A)&\le-4.3934\times10^{-6}<0.\label{eq:A3}
\end{align}
Thus its positive spectral projector $P_+$ has rank two and uniquely maximizes $\Tr(A\gamma)$ over $0\le\gamma\le I$ of finite form cost. At its own cost $R_*=\Tr(HP_+)$,
\begin{gather}
 F(R_*)=\Tr(BP_+)=C_2(R_*),\label{eq:ownbudget}\\
 C_2(R_*)-C_1(R_*)\ge2.5469\times10^{-5},\nonumber\\
 30<R_*\le466.189898<467.\label{eq:Rstar}
\end{gather}
\end{theorem}
This is a statement about the exact spectral projector of the penalized continuum operator. Its cost is not proved equal to $204$, and the finite trial columns are not asserted to be that projector. The bounds~\eqref{eq:C2high}--\eqref{eq:Fhigh} and the structural assertion~\eqref{eq:ownbudget} must remain distinct.

Figures~\ref{fig:lowbudget} and~\ref{fig:highbudget} illustrate the certified comparisons without interpolating the unproved budget region.

\section{From continuum inequalities to certificates}\label{sec:certification}
A feasible state gives a lower bound, but beating every competing one-particle state requires a continuum upper bound. Near-optimality among all sectors requires a further upper bound on the sum of positive penalized modes. The certificates therefore have two logically different jobs: control the full physical action, including its unevaluated tail, and isolate the relevant eigenvalue indices. The common route is summarized below; Appendices~\ref{app:comparator}--\ref{app:spectral} give the analytic details.
\subsection{Penalization and the full output tail}
The general variational inequality is
\begin{equation}\label{eq:weakdual}
 F(R)\le\mu R+\Tr(B-\mu H)_+,\qquad \mu>0.
\end{equation}
Compactness and a supporting-line argument give equality after minimizing over $\mu$ (Appendix~\ref{app:geometry}). The calculations need only the displayed upper inequality, not numerical identification of an exact dual minimizer.

Set
\begin{equation}\label{eq:inputs}
 \begin{split}
 b&=0.038570734703968,\quad C=0.038743417907975,\\
 \ell&=0.038449968177568,\quad d=C-\ell.
 \end{split}
\end{equation}
These are continuum enclosures from~\eqref{eq:capacitynumbers}--\eqref{eq:singlebounds}, not assumed norms of a finite matrix. For $t>0$, let
\begin{equation}
 T_t=(H+t)^{-1/2}B(H+t)^{-1/2}.
\end{equation}
Removing the leading positive mode of $B$ gives $\lambda_2(T_t)\le d/(3+t)$. A normalized trial for $T_t$ is obtained from a finite physical orbital $f$ as
\begin{equation}
 g=\frac{(H+t)^{1/2}f}{\sqrt{s}},\qquad
 s=\ip f{Hf}+t\norm f^2.
\end{equation}
Its Rayleigh quotient is $\vartheta=\ip f{Bf}/s$. Its residual needs the whole continuum action, including all unevaluated oscillator coefficients:
\begin{equation}\label{eq:weightedaction}
 \norm{T_tg}^2=\frac1s\sum_{j\ge0}\frac{|\ip{\chi_j}{Bf}|^2}{4j+3+t}.
\end{equation}
Appendix~\ref{app:action} derives the exact current/Laguerre recurrence used to enclose the first $M$ coefficients. The remaining sum is bounded using
\begin{equation}\label{eq:fullspectrum}
 B^2\le(b-1)B+bI,
\end{equation}
which follows from $(x+1)(b-x)\ge0$ on the \emph{whole} spectral interval $[-1,b]$. If $U$ bounds $\norm{Bf}^2$ from above and $L_M$ bounds the first $M$ squared coefficients from below, then
\begin{equation}\label{eq:tail}
 \sum_{j\ge M}\frac{|\ip{\chi_j}{Bf}|^2}{4j+3+t}
 \le\frac{U-L_M}{4M+3+t}.
\end{equation}
Neither $M$ nor the input support is a momentum cutoff. In particular, the small positive spectral ceiling $b$ cannot replace $\norm B\le1$.

A classical Temple residual bound~\cite{Zhu2013}, with outward Rayleigh and variance intervals, provides $\lambda_1(T_t)\le\mu$. Therefore
\begin{equation}\label{eq:formupper}
 B\le\mu(H+t),\qquad C_1(R)\le\mu(R+t).
\end{equation}
The code rounds $\mu$ upwards to an exact dyadic rational. The model-specific contribution is the evaluated physical action and its infinite-tail control; generalized Rayleigh quotients and residual bounds are standard spectral tools.

\subsection{One positive penalized mode and low-budget ordering}
For the four low-budget certificates, $\mu$ also satisfies $d-3\mu<0$. Min--max gives
\begin{equation}
 \lambda_j(B-\mu H)\le\lambda_j(B_+)-3\mu\quad(j\ge2).
\end{equation}
A positive trial proves that the penalized operator has exactly one positive eigenvalue. Combining its largest-eigenvalue bound with~\eqref{eq:weakdual} yields $F(R)\le\mu(R+t)$. Summing the remaining positive eigenvalues of $B$ before estimating gives the stronger fixed-sector inequality
\begin{equation}\label{eq:fixedupper}
 C_N(R)\le\mu(R+t)+d-3\mu(N-1),\quad N\ge2.
\end{equation}
This uses Pauli occupation. It must not be applied to arbitrary sector mixtures as though they had $N\ge2$. Nor may $3$ be replaced by the second oscillator cost $7$: eigenvectors of $B-\mu H$ need not be orthogonal to the ground state of $H$.

A partition at ten exact rational nodes includes the lower-chord knots and all pairwise line intersections in $[10,30]$. Evaluating the lower chords against the minimum of the four $N=2$ lines in~\eqref{eq:fixedupper} at these nodes gives~\eqref{eq:lowgap}. Table~\ref{tab:resources} uses each state's separately accepted all-sector certificate; the interval statement additionally uses their common envelope.

\subsection{The global third-mode exclusion}
At the high-budget penalty, the one-positive-mode test no longer suffices. The physical continuum majorant is therefore used to enclose indexed ordinary eigenvalues:
\begin{align}
 \lambda_1(B)&\le0.038570724703855227,\nonumber\\
 \lambda_2(B)&\le0.000167784928663934=:u_2,\label{eq:indexed}\\
 \lambda_3(B)&\le0.000004612121768090=:u_3.\nonumber
\end{align}
The slightly improved first endpoint is not silently substituted into calculations that used the older $b$. A two-dimensional positive compression of $B-\mu H$ proves~\eqref{eq:A2}, while $\lambda_3(B-\mu H)\le u_3-3\mu$ proves~\eqref{eq:A3}. The finite compression proves \emph{at least} two positive modes; the continuum third-mode ceiling is what proves \emph{exactly} two.

A further residual certificate isolates the second generalized eigenvalue at a different shift $z$. It accounts explicitly for possible overlap with the leading ordinary mode and retains the negative spectrum in its squared-norm estimate. With $z=20$ the accepted bound gives $\lambda_2(B-\mu H)\le\mu z$, so
\begin{equation}\label{eq:twoF}
 F(R)\le\mu(R+t+z).
\end{equation}
Together with the specified two-orbital state and~\eqref{eq:formupper}, this proves~\eqref{eq:C2high}--\eqref{eq:Fhigh}. Appendix~\ref{app:spectral} supplies the isolation conditions; the exact $\mu,t$ and all accepted and rejected shift tests are in the certificate register. No eigenvalue index is certified merely by naming a numerical vector ``second.''

\section{Discussion and scope}\label{sec:discussion}
The two particle-number questions have different answers. Without a common moment budget, every additional occupied positive mode increases the optimum, yet the total converges to a finite capacity. Under a common budget, the additional orbital must justify its share of the kinetic and localization cost. The certified inequalities show that this tradeoff can favor one particle at lower cost and two at higher cost. They do not make particle number alone a monotone resource.

The result is specific to the selected weighted sum of two uncentered moments. Its weight has not been optimized, and finite moments do not establish an economical state-preparation protocol. Real trial states provide the lower bounds, while the upper bounds cover complex competitors. Fixed-sector comparisons allow mean-cost mixtures within a sector; the all-sector problem additionally allows vacuum and mixtures of sectors. In particular, near-optimality of a specified state does not identify the exact optimizer or the optimal sector at $R=204$.

The setting has no interactions, extra spin channels, sequential detector model, or compact spatial-support constraint. A one-window capacity also does not conflict with the unbounded growth with the number of observation windows proved by Fewster and Kirk-Karakaya~\cite{FewsterKirk2025}: the resource allowed to grow there is different. Our rigorous enclosure of the ordinary single-particle maximum should likewise be distinguished from the more precise, non-certified numerical estimates discussed in that work.

The main unresolved quantitative questions are the location and possible multiplicity of the crossings of $C_1$ and $C_2$, the exact optimizer at $R=204$, and the cost of the exact two-mode projector. The capacity enclosure could also be tightened. Fixed-band asymptotics preserved in the companion findings note do not settle a full-half-line asymptotic law. These are further questions, not premises of the strict inequalities proved here.

\section{Computational evidence and formal scope}\label{sec:verification}
The numerical results combine written continuum arguments, finite dyadic witnesses, and outward integer/rational arithmetic with explicit tails. Floating-point eigensolvers propose vectors and factors; they do not certify the reported endpoints. The physical action is evaluated by the recurrence in Appendix~\ref{app:action}, without numerical quadrature or a fitted momentum cutoff. Appendix~\ref{app:register} gives a claim-oriented route to the evidence and distinguishes small consequence checks from native action replay. Neither kind of execution proves the analytic continuum premises by itself.

Two separate Lean developments have accepted, limited scopes in the supplied records. The earlier baseline covers the physical weighted zero-extension/form-domain identification, the sharp normalized inequality $EQ\ge9/4$, and its one-particle positive-density feasibility specialization under the stated hypotheses. The scalar supplement verifies the exact piecewise-affine gap for every real $R\in[10,30]$, including its minimum at $R=30$. Its application to capacities is conditional on the native feasible-chord and affine continuum upper bounds. Neither development formalizes the trace-class backflow theorem, the native spectral endpoints, or the high-budget comparison. Later focused modules have separate validation histories and are not included in the earlier final acceptance. Exact arithmetic and successful replay are not Lean kernel verification.

The archive retains the original acceptance boundaries, historical discrepancies and their reconciliations, as well as the execution receipts. The present editorial review and its finite checks are recorded separately. In particular, repeated internal criticism is not a substitute for external scrutiny of the special-function remainder estimates, physical compression and interval implementation.

\section*{Research contributions and AI use}
Mark Gladden conceived and directed AbPh at EQP AI, engineered its prototype orchestration and catalyst workflow, developed controls, and supervised the research, criticism, repair, formalization and publication preparation. AI models contributed substantively to hypothesis generation, derivations, proof drafts, code, literature comparisons, criticism and writing; this attribution does not imply that the named author personally performed every derivation. Catalyst prompts were exploratory inputs, not scientific evidence for either the backflow results or the effectiveness of the workflow.

The supplied reviews and the present independent AI assessment are not external human peer review. Earlier blinded reviews do not cover every later resource extension. This revision changes presentation and source documentation without introducing a new scientific strengthening; its changes and checking scope are logged separately.

\par\medskip\noindent \textbf{Lean coverage update (December 2026).} The \href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-04-000092&version=1}{Palomar registration} covers Theorem~1 and bounded-band Proposition~1. \href{https://github.com/LeanPool/lean-pool/pull/1170}{Merged Lean Pool PR~\#1170} contains the twelve selected declarations, including a conditional low-budget comparison under supplied physical bounds. The actual low-budget numerical trial and continuum spectral certificates fall outside that conditional formal result.
\par

\section*{Acknowledgments and availability}
EQP AI supported the research workflow. The cited researchers supplied the formulations and tools credited where used; citation implies neither participation nor endorsement. The review package contains the editable article, unchanged cumulative scientific lineage, exact witnesses, proof and certificate map, replay instructions, and preserved comparison sources. A public versioned repository, persistent identifier, and release licensing for the research code and data remain to be supplied before journal submission. Comparison manuscripts are for private scholarly use and retain their original rights notices.

\clearpage
\onecolumn
\appendix
\numberwithin{equation}{section}
\renewcommand{\theequation}{\thesection\arabic{equation}}
\section{Trace-class positivity from the three-angle representation}\label{app:trace}
This appendix gives the summability argument independently of the numerical enclosure. The metaplectic relation and the Hermite half-line matrix elements have the precedents discussed in Refs.~\cite{Trillo2023,Tsirelson2006,Zaw2022,ZawScarani2025}. What is needed here is a trace-class cancellation, stronger than the Hilbert--Schmidt information supplied by a squared trace moment.

\subsection{The physical projection and the three blocks}
Temporarily set $\hbar=1$ and write $\tau=T/(2m)$. The canonical variables
\begin{equation}
 x'=\sqrt{\sqrt3\,\tau}\,P,\qquad p'=-X/\sqrt{\sqrt3\,\tau}
\end{equation}
obey $[x',p']=i$. Writing complements of half-plane projections in~\eqref{eq:Omega} gives
\begin{equation}\label{eq:threeangles}
 \Omega=P_0+P_1+P_2-2I=3Q_3-2I,\quad
 P_k=\Theta\!\left(x'\cos\frac{2\pi k}{3}+p'\sin\frac{2\pi k}{3}\right),\quad
 Q_3=\frac13\sum_{k=0}^2P_k.
\end{equation}
The original positive-momentum projection is precisely $P_0=\Theta(x')$. In the dimensionless normalization, $x'=\sqrt{2\sqrt3}\,u$. Consequently $B$ is the compression $P_0\Omega P_0$ on $\ran P_0$, not an independently chosen or averaged projection.

Let
\begin{equation}
 c_j=4^{-j}\binom{2j}{j},\qquad
 p_j=(-1)^j\pi^{-1/4}\sqrt{c_j},\qquad
 r_j=\sqrt{4j+2}\,p_j,
 \qquad U_{jt}=\frac{p_jr_t}{2(t-j+1/2)}.\label{eq:signmatrix}
\end{equation}
The matrix $U$ is the even/odd block of $\operatorname{sgn}(x')$ in the normalized oscillator basis, hence is an \emph{infinite} unitary matrix. Its entries also follow by integrating the Hermite Wronskian at zero. Finite corners are not unitary.

Averaging the three rotations retains oscillator index differences divisible by three. Label the blocks by $s=0,1,-1$, with even indices $2(3j+s)$ and odd indices $2(3t+s+1)+1$. The exceptional even index $s=-1,j=0$ is deleted; the corresponding odd index $t=0$ is physical and remains. Put $P_s=I$ except $P_{-1}=I-|e_0\rangle\langle e_0|$, and define positive diagonal weights
\begin{align}
 a_s(j)&=3^{1/4}\sqrt{c_{3j+s}/c_j},\nonumber\\
 b_s(t)&=3^{-1/4}\sqrt{\frac{4(3t+s+1)+2}{4t+2}\frac{c_{3t+s+1}}{c_t}}.\label{eq:weights}
\end{align}
The artificial $a_{-1}(0)$ may be set to $9/8$; it is always removed by $P_{-1}$. With $A_s=\diag a_s$ and $D_s=\diag b_s$, the corrected block is
\begin{equation}\label{eq:Omegablock}
 \Omega_s=-\frac12
 \begin{pmatrix} I_{\ran P_s}&P_sA_sUD_s\\D_sU^*A_sP_s&I\end{pmatrix}.
\end{equation}
The minus sign follows from the selected global Hermite indices in~\eqref{eq:signmatrix}.

\subsection{Cancellation of the non-summable first-order terms}
Set $J=\diag((j+1)^{-1})$. The central-binomial expansion, or the first-order gamma-ratio terms controlled by~\eqref{eq:scalarremainder}, gives
\begin{equation}\label{eq:weightsasympt}
 A_s=I+\kappa_sJ+R_{a,s},\qquad
 D_s=I-\kappa_sJ+R_{b,s},\qquad
 \kappa_s=\frac{1-2s}{24},
\end{equation}
where the diagonal remainders are $O((j+1)^{-2})$ and therefore trace class. The exceptional artificial entry changes only a finite-rank term. The diagonal $J$ is Hilbert--Schmidt but not trace class, so the opposite signs in~\eqref{eq:weightsasympt} matter.

Let $\alpha_j=p_j/(j+1)$ and $\beta_j=r_j/(j+1)$. Both sequences lie in $\ell^2$, since $p_j=O(j^{-1/4})$ and $r_j=O(j^{1/4})$. Direct substitution into~\eqref{eq:signmatrix} gives the exact identity
\begin{equation}\label{eq:commutator}
 [J,U]=\frac12|\alpha\rangle\langle\beta|-\frac12JUJ\in\mathfrak S_1.
\end{equation}
The first term is rank one and the second is a product of two Hilbert--Schmidt operators and a bounded operator. Expanding~\eqref{eq:weightsasympt},
\begin{equation}\label{eq:tracecancel}
 A_sUD_s-U=\kappa_s[J,U]-\kappa_s^2JUJ
       +R_{a,s}UD_s+(I+\kappa_sJ)UR_{b,s}\in\mathfrak S_1.
\end{equation}
Thus the weighted block is a trace-class perturbation of a unitary block, even though estimating the two first-order diagonal errors separately would give a divergent trace bound.

Replace $A_sUD_s$ in~\eqref{eq:Omegablock} by $U$ to define $\Omega_{0,s}$. Because $\norm{P_sU}\le1$, $\Omega_{0,s}\le0$. The off-diagonal perturbation has positive trace at most $\frac12\norm{A_sUD_s-U}_1$. The positive-contraction variational formula now gives
\begin{equation}\label{eq:tracebound}
 \Tr\Omega_+\le\frac12\sum_{s=0,1,-1}\norm{A_sUD_s-U}_1<\infty.
\end{equation}
One may first take finite-rank contractions and then use monotone spectral cutoffs. In particular, this bounds the trace of the positive part without claiming that $\Omega$ itself is trace class.

If $E$ is an orthogonal projection and $D$ is self-adjoint with trace-class positive part, the same variational formula yields
\begin{equation}
 \Tr( EDE|_{\ran E})_+\le\Tr D_+.
\end{equation}
Indeed $E\gamma E$ remains a positive contraction. Applying this to $D=\Omega$, $E=P_0$ proves $B_+\in\mathfrak S_1$. This is not the generally false assertion $(EDE)_+\le ED_+E$ in operator order. The noncompactness of $B$ established in Ref.~\cite{Penz2006} is compatible with trace-class positivity.

The infinite positive ladder proved next implies the nonattainment assertions of Theorem~\ref{thm:capacity}. Equality in the all-sector positive trace would require occupation one in every strictly positive eigenmode, giving infinite mean particle number. Fixed-$N$ filling is attained in the unrestricted Hilbert space; no assertion that those exact eigenfunctions all have bounded preparation moments is needed.

\section{Band spectra and constrained-state geometry}
\subsection{Both signs on every bounded band}\label{app:band}
Let $I=(a,b)$, $0\le a<b<\infty$. Define $\mathcal T:L^2(I)\longrightarrow L^2(-1,1)\oplus L^2(-1,1)$ by
\begin{equation}
 (\mathcal T f)(t)=\begin{pmatrix}\int_I e^{-itu^2}f(u)du\\[2pt]\int_I u e^{-itu^2}f(u)du\end{pmatrix},
 \qquad \mathcal J=\begin{pmatrix}0&I\\I&0\end{pmatrix}.
\end{equation}
Both components are Hilbert--Schmidt on these bounded intervals. Integrating in $t$ gives
\begin{equation}\label{eq:bandfactor}
 B_I=-\frac1{2\pi}\mathcal T^*\mathcal J\mathcal T\in\mathfrak S_1.
\end{equation}
To prove dense range, suppose $\mathcal T^*(g,h)=0$. The entire functions
\begin{equation}
 F(z)=\int_{-1}^1 e^{itz}g(t)dt,\qquad G(z)=\int_{-1}^1 e^{itz}h(t)dt
\end{equation}
satisfy $F(u^2)+uG(u^2)=0$ for almost every $u\in I$. Continuity and the identity theorem extend this to every complex $u$. Taking the even and odd parts gives $F=G=0$; uniqueness of the Fourier transform gives $g=h=0$. Hence $\mathcal T^*$ is injective and $\ran\mathcal T$ is dense.

The exchange operator $\mathcal J$ has infinite-dimensional positive and negative eigenspaces. Choose any finite orthonormal collection in either eigenspace and approximate it sufficiently closely by vectors in $\ran\mathcal T$. Its Gram matrix for the definite form remains definite. Pulling the vectors back through $\mathcal T$ gives arbitrarily large definite subspaces for $B_I$, with the sign reversed by~\eqref{eq:bandfactor}. Min--max proves infinitely many eigenvalues of each sign. Finally, $\mathcal T$ is injective: its first component is the Fourier transform of the integrable density obtained from $f$ by $x=u^2$, which vanishes only for $f=0$. Since $\mathcal T^*$ is also injective and $\mathcal J$ invertible,~\eqref{eq:bandfactor} implies $\ker B_I=0$.

Every finite definite subspace can be approximated by functions in $C_c^\infty(I)$ while retaining definiteness and linear independence. Such orbitals have finite moments after zero extension. Extending the positive subspaces by zero and applying min--max proves infinitely many positive modes for $B$, and then for $\Omega$ by its physical compression. Nothing in this proof supplies a uniform resource cap for the increasing family.

\subsection{Feasibility, compactness, and Slater optimizers}\label{app:geometry}
For general $a>0$, let $H_a=au^2+a^{-1}q^2$ on $\calV$. Scaling the Dirichlet half-oscillator gives the simple eigenvalues $4j+3$. The elementary filling argument proves~\eqref{eq:feasible}. It also shows, for noninteger $\Tr\gamma=N+\theta$ with $0\le\theta<1$,
\begin{equation}
 \Tr(H_a\gamma)\ge N(2N+1)+(4N+3)\theta.
\end{equation}
A bounded resource therefore bounds the mean number, but not the rank of every feasible density.

For separate caps $E_0,Q_0>0$ at fixed $N$, feasibility is equivalent to
\begin{equation}
 E_0Q_0\ge\frac{[N(2N+1)]^2}{4}.
\end{equation}
Indeed, minimizing $aE+a^{-1}Q\ge S_N$ over $a$ gives necessity. Occupying the first $N$ modes of $H_a$ gives $E=S_N/(2a)$ and $Q=aS_N/2$ by the oscillator virial identity. Choosing $a=S_N/(2E_0)$ gives sufficiency. The $N=2$ threshold is $E_0Q_0\ge25$; it is a feasibility threshold, not a positive-backflow threshold.

Let $P_m$ project onto the first $m$ oscillator modes. For $0\le\gamma\le I$ and $\Tr(H_a\gamma)\le R$, positivity gives
\begin{equation}\label{eq:compacttail}
 \Tr(P_m^\perp\gamma)\le\frac R{4m+3},\qquad
 \norm{\gamma-P_m\gamma P_m}_1
 \le\frac R{4m+3}+\frac{2R}{\sqrt{3(4m+3)}}.
\end{equation}
The off-diagonal bound follows by Hilbert--Schmidt factorization of $\gamma^{1/2}$ and $\Tr\gamma\le R/3$. Finite corners are bounded in finite dimensions. Positivity, the Pauli cap, and lower semicontinuity of the form trace make the set closed, so~\eqref{eq:compacttail} proves trace-norm compactness. A fixed trace is also closed. Since $B$ is bounded, the constrained maxima exist.

For completeness, the fixed-$N$ Slater assertion follows directly from the established expectation-constrained geometry exemplified by Weis and Shirokov~\cite{WeisShirokov2020}. Suppose an extreme point has two fractional occupation eigenvalues. Their eigenvectors belong to $\calV$: each nonzero occupation contributes a nonnegative term to the finite form trace. The form matrix on their span is therefore finite. On the complex two-dimensional span of their eigenvectors, Hermitian perturbations form a real vector space of dimension four. Requiring zero trace and preserving either the weighted cost alone, or both separate moments, imposes at most three real linear equations. A nonzero perturbation exists, and a sufficiently small perturbation of either sign preserves the Pauli interval and all constraints. This contradicts extremality. Exactly one fractional occupation is excluded by integer total trace. Hence every extreme point is a rank-$N$ projector, and a maximizing face has a Slater extreme point. This argument neither restricts the orbitals to be real nor extends to arbitrarily many constraints.

Mixing fixed-$N$ feasible densities proves concavity of $C_N$ on $[S_N,\infty)$ and hence continuity on $(S_N,\infty)$. This justifies the crossing conclusion of Theorem~\ref{thm:reversal}. For variable particle number, $F$ is finite, concave and nondecreasing. Smooth finite-moment approximations to finite collections of positive $B$ modes show $F(R)\to\CF^+$ as $R\to\infty$. Theorem~\ref{thm:capacity} and compactness imply $F(R)<\CF^+$ at every finite $R$. Concavity then makes $F$ strictly increasing.

At any $R>0$ a supporting slope $\mu$ is positive: a zero supporting slope would force $F$ constant thereafter. For this slope, weak duality~\eqref{eq:weakdual} is an equality, giving
\begin{equation}\label{eq:dualidentity}
 F(R)=\min_{\mu>0}\{\mu R+\Tr(B-\mu H)_+\}.
\end{equation}
The operator $B-\mu H$ has compact resolvent and finitely many nonnegative eigenvalues. Equality in the supporting bound restricts an optimum to this finite-dimensional subspace, filling positive modes and possibly occupying zero modes. With only one remaining cost constraint, an extreme optimum has at most one fractional occupation. It can therefore be represented by at most two adjacent-sector Slater states. Their individual costs need not both be at most $R$. These are applications of standard spectral and convex principles, not a new general duality theorem.

\section{The finite continuum majorant}\label{app:comparator}
The ordinary upper bounds require more than a finite corner of the kernel. This appendix specifies the analytic reduction used by the supplied certificates. The complete coefficient assembly, exact scalar routines, and dyadic witnesses are retained in the supporting source archive; the evidence map identifies their locations. We distinguish three approximations: a trace-controlled replacement of the corrected blocks, a finite retention of their negative background, and a positive-semidefinite bound on the \emph{physical} feature Gram matrix.

\subsection{Matched functional calculus and a scalar remainder}
Keep $J,U,\alpha,A_s,D_s$ from Appendix~\ref{app:trace}, and define
\begin{equation}\label{eq:rankone}
 D=\diag\frac1{j+3/2},\qquad K=UDU^*=J-\tau_0|\alpha\rangle\langle\alpha|,
 \qquad \tau_0=\frac{\sqrt\pi}{2}.
\end{equation}
For example, direct substitution gives $JU-UD=|\alpha\rangle\langle\xi|/2$, with $\xi_t=r_t/(t+3/2)$, and the beta-function sum gives $U\xi=\sqrt\pi\alpha$. All vectors here are square summable. This is a concrete version of the classical rank-one change of half-line resolvent under a boundary-condition change, not a new rank-one perturbation principle. Derezi\'nski and Lee give the Krein formula in their Eq.~(2.38) and identify the Neumann and Dirichlet half-oscillators in Remark~4.10~\cite{DerezinskiLee2025}.

Extend the central-binomial factor to $c_x=\Gamma(x+1/2)/(\sqrt\pi\Gamma(x+1))$. The identity $c_xc_{x+1/2}=1/[\pi(x+1/2)]$ implies $b_s(x)=a_s(x+1/2)^{-1}$. On the spectral points set $f_s(h)=a_s(h^{-1}-1)$, $f_s(0)=1$, retaining the deleted artificial value when needed. Thus
\begin{equation}\label{eq:matchedfunctional}
 M_s:=A_sUD_sU^*=f_s(J)f_s(K)^{-1}
 =I+[f_s(J)-f_s(K)]f_s(K)^{-1},\qquad \norm{f_s(K)^{-1}}<\frac65.
\end{equation}
The difference in brackets preserves the cancellation; separately approximating the two weights does not.

Let $L_s(h)=\sum_{k=1}^6\ell_{s,k}h^k$, with the exact coefficients
\begin{center}\small
\begin{tabular}{crrrrrr}
\toprule
$s$ & $\ell_{s,1}$ & $\ell_{s,2}$ & $\ell_{s,3}$ & $\ell_{s,4}$ & $\ell_{s,5}$ & $\ell_{s,6}$\\
\midrule
$0$ & $1/24$ & $1/24$ & $203/5184$ & $59/1728$ & $4261/155520$ & $637/31104$\\
$1$ & $-1/24$ & $-1/48$ & $-41/5184$ & $-5/3456$ & $59/155520$ & $-7/62208$\\
$-1$ & $1/8$ & $19/144$ & $79/576$ & $1459/10368$ & $7441/51840$ & $82459/559872$\\
\bottomrule
\end{tabular}
\end{center}
Write $p_s,q_s$ for the degree-six Taylor polynomials of the \emph{entire} functions $e^{L_s}$ and $e^{-L_s}$, respectively. Their coefficients are obtained exactly from $p_{s,0}=1$ and
\begin{equation}
 p_{s,n}=\frac1n\sum_{k=1}^n k\ell_{s,k}p_{s,n-k},
\end{equation}
with $-\ell_{s,k}$ for $q_s$. No convergent infinite expansion of the gamma ratio at $h=0$ is asserted. The uniform remainder is
\begin{equation}\label{eq:scalarremainder}
 |f_s(h)-p_s(h)|\le320000h^7,\qquad
 |f_s(h)^{-1}-q_s(h)|\le320000h^7,\qquad 0\le h\le1/64.
\end{equation}

Here is the remainder argument, to specify the analytic input to the integer calculation. Gamma triplication and the digamma integral give
\begin{align}
 \log f_s(1/y)&=\int_0^\infty e^{-yt}\mathcal L_s(t)\,dt,\nonumber\\
 \mathcal L_s(z)&=\frac{e^z\bigl(\sum_{a\in\mathcal A_s}e^{-az}-\sum_{b\in\mathcal B_s}e^{-bz}\bigr)}{2z(1-e^{-z})},\label{eq:laplace}\\
 \mathcal A_s&=\{(s+1/2)/3,(s+3/2)/3,(s+5/2)/3,1\},\nonumber\\
 \mathcal B_s&=\{(s+1)/3,(s+2)/3,(s+3)/3,1/2\}.\nonumber
\end{align}
Equal cardinalities and sums remove the zero singularity. On $|z|\le1$, cancel the constant and linear terms in the numerator and use $|1-e^{-z}|\ge(3-e)|z|>|z|/4$ to obtain $|\mathcal L_s(z)|<160$. For real $t\ge1/2$, $|\mathcal L_s(t)|\le24e^{7t/6}$. Cauchy's estimate and splitting the Laplace integral at $1/2$ then give, for $y\ge48$,
\begin{equation}
 |\log f_s(1/y)-L_s(1/y)|
 \le320\,6!\,y^{-7}+736e^{-y/2}/y.
\end{equation}
For $y\ge64$ this is at most $230401y^{-7}$: $y^6e^{-y/2}$ decreases there, and $736\,64^6e^{-32}<1$, verified by a positive Taylor lower sum for $e^{32}$. The coefficient table gives $\sum_{k=1}^6|\ell_{s,k}|2^{-k}<1/4$. Hence $|e^{\pm L_s(h)}|<4/3$ on $|h|=1/2$. The real gamma-ratio estimate $|\log a_s(x)|<7/(50x)$ for $x\ge2$ puts the other exponential inside the same real bound. The mean-value and Cauchy remainder constants add to
\begin{equation}
 \frac43\,230401+\frac{(4/3)2^7}{1-1/32}<320000,
\end{equation}
proving~\eqref{eq:scalarremainder}. The supporting analytic source supplies the positive-real gamma-ratio remainder and rational checks of these elementary constants.

\subsection{Finite heads and a trace-controlled block error}
Set $\zeta_j=(j+1)^{-1}$, $d_j=(j+3/2)^{-1}$ and
\begin{equation}
 r^a_j=a_s(j)-p_s(\zeta_j),\qquad r^d_j=b_s(j)^{-1}-p_s(d_j),\qquad
 r^b_j=b_s(j)-q_s(d_j).
\end{equation}
For a retained head $n$, define
\begin{align}
 F_{s,n}&=p_s(J)-p_s(K)+\sum_{j<n}r^a_j|e_j\rangle\langle e_j|
                  -\sum_{j<n}r^d_j|Ue_j\rangle\langle Ue_j|,\nonumber\\
 G_{s,n}&=q_s(K)+\sum_{j<n}r^b_j|Ue_j\rangle\langle Ue_j|,
 \qquad M_{s,n}=I+F_{s,n}G_{s,n}.\label{eq:finitecomparator}
\end{align}
Although $G_{s,n}$ is not finite rank, $F_{s,n}$ is. Indeed, telescoping powers in~\eqref{eq:rankone} puts the range of $p_s(J)-p_s(K)$ in $\operatorname{span}\{\alpha,J\alpha,\ldots,J^5\alpha\}$. For a scalar prefix $M\ge\max(n,64)$ let
\begin{align}
 \Delta_F&=\sum_{n\le j<M}(|r^a_j|+|r^d_j|)+\frac{2(320000)}{6M^6},\nonumber\\
 \Delta_b&=\max\left\{\max_{n\le j<M}|r^b_j|,\frac{320000}{M^7}\right\}.\label{eq:residuals}
\end{align}
Summing~\eqref{eq:scalarremainder} yields
\begin{equation}\label{eq:blockerror}
 \norm{M_s-M_{s,n}}_1\le\frac65\Delta_F+\norm{F_{s,n}}_1\Delta_b.
\end{equation}
The Hermitian off-diagonal dilation in~\eqref{eq:Omegablock} has positive trace at most one half of this bound. Summing the three sectors gives the allowance $e$ used below. With $n=8$ and scalar prefix $M=2048$, $e$ is approximately $1.316103\times10^{-7}$. It is already a positive-trace allowance, not a full trace norm to be halved again.

\subsection{Retaining negative directions before physical compression}
After applying $U^*$ to the odd sector, the nonpositive reference block is $-W_sW_s^*$, where
\begin{equation}
 W_sx=2^{-1/2}(P_sx,x),\qquad W_s^*W_s=(I+P_s)/2.
\end{equation}
In the exceptional sector $W_s$ is \emph{not} an isometry. Choose a finite feature frame $\mathcal F$ containing the head, transformed head, moment columns $J^k\alpha$, and specified finite-support auxiliary columns. If an integer-dyadic factor $A$ satisfies
\begin{equation}
 \norm{A^*\mathcal F^*\mathcal F A-I}\le\eta<1,
 \qquad Q=\frac{\mathcal F AA^*\mathcal F^*}{1+\eta},
\end{equation}
then $0\le Q\le I$ and $-W_sW_s^*\le-W_sQW_s^*$. Combining this finite negative part with~\eqref{eq:finitecomparator}, and then applying the actual projection $P_0$, produces a finite physical feature map $\mathcal V$ and Hermitian coefficient matrix $C_0$. There is a self-adjoint remainder $E$ such that
\begin{equation}\label{eq:operatorcomparison}
 B\le\mathcal V C_0\mathcal V^*+E,
 \qquad \Tr E_+\le e.
\end{equation}
The principal ordinary certificate has $42$ features per transformed component and total coefficient dimension $252$. These counts are neither particle numbers nor cutoffs of the physical momentum domain.

\subsection{The physical Gram bound}
Physical compression couples the three sectors. The cross-transform is
\begin{equation}\label{eq:crosstransform}
 \mathcal U_{st}=\frac{(-1)^{s+t+1}}3P_sA_sU_\delta D_tU^*,\qquad
 (U_\delta)_{j\ell}=\frac{p_jr_\ell}{2(\ell-j+\delta)},\qquad
 \delta=\frac12+\frac{t-s}{3}.
\end{equation}
The five shifts are $-1/6,1/6,1/2,5/6,7/6$. The assembled transform has norm one; individual shifted blocks are not assumed unitary. Its infinite sums can be evaluated by the meromorphic beta identity
\begin{equation}
 S(z)=\operatorname B(z,1/2)=\sum_{\ell\ge0}\frac{c_\ell}{\ell+z}.
\end{equation}
All arguments avoid the nonpositive-integer poles. For $\delta\ne1/2$,
\begin{equation}\label{eq:cauchyproduct}
 (U_\delta U^*)_{jk}
 =\frac{p_jp_k(j+1/2-\delta)S(\delta-j)}{\sqrt\pi(j-k+1/2-\delta)};
\end{equation}
for $\delta=1/2$ the product is $I$. This follows by partial fractions; the second beta term vanishes at $1/2-k$ for $k\ge1$, and its coefficient vanishes for $k=0$. For the moment columns $v_k=J^k\alpha$,
\begin{equation}
 (U^*v_k)_\ell=r_\ell P_k(d_\ell),\quad
 P_0(d)=d/\sqrt\pi,\quad P_{k+1}(d)=dP_k(d)+\tau_0\ip\alpha{J^k\alpha}\,d/\sqrt\pi.
\end{equation}
These identities, beta derivatives, and finite sums for auxiliary columns evaluate the required transforms without oscillatory quadrature. The full assembly formulas are retained with the computational source.

Retaining exact odd weights below $128$ and the degree-six polynomial afterwards bounds the relative error of the global transform by
\begin{equation}
 \epsilon=\frac{625}{549755813888}.
\end{equation}
Let $X,Y$ be the complete even and odd feature maps, with Grams $g_x=X^*X$, $g_y=Y^*Y$. Let $X_H,T_H$ be the first $K_o$ rows of $X$ and the approximated transformed odd map. Then
\begin{equation}
 T_x=g_x-X_H^*X_H\ge0,\qquad T_y=(1+\epsilon)^2g_y-T_H^*T_H\ge0.
\end{equation}
Cauchy--Schwarz on the unevaluated rows and $2ab\le\theta a^2+\theta^{-1}b^2$ give
\begin{equation}\label{eq:Gramupper}
 G:=\mathcal V^*\mathcal V\le G^\uparrow
 =\frac12\begin{pmatrix}(1+\epsilon)g_x+\theta T_x&X_H^*T_H\\
 T_H^*X_H&(1+\epsilon)g_y+\theta^{-1}T_y\end{pmatrix}.
\end{equation}
The accepted choice is $K_o=16384$, $\theta=100$. Deleting $T_x,T_y$ would lose the continuum upper bound, even though the input auxiliary columns have finite support.

Finally, dyadic factors $a,b$ and an outward residual $\varrho$ certify
\begin{equation}
 \norm{aa^*-C_0-bb^*}\le\varrho,\qquad T=aa^*+\varrho I\ge C_0,\quad T\ge0.
\end{equation}
Equations~\eqref{eq:operatorcomparison} and~\eqref{eq:Gramupper} imply
\begin{align}
 \CF^+&\le\Tr(G^\uparrow T)+e,\label{eq:capacitycertificate}\\
 \lambda_j(B)&\le\lambda_j(a^*G^\uparrow a)+\varrho\Tr G^\uparrow+e.\label{eq:indexcertificate}
\end{align}
The finite eigenvalue enclosures themselves use dyadic eigenvector residuals, not trusted floating eigenvalues. If $\norm{W^*W-I}\le\eta<1$ and $\norm{S-W\Lambda W^*}\le\varepsilon$, polar normalization bounds the ordered eigenvalues by those of $\Lambda$ plus $\varepsilon+3\eta\norm\Lambda$. These residuals, scalar uncertainties, and $e$ all enter the reported endpoints. The same numerical proposal can be rejected if its exact residual is too large.

\section{The half-line physical action and moment evaluation}\label{app:action}
This appendix specifies the recurrence underlying the resource certificates. The oscillator is a basis and a resource form only; the particle still evolves freely. Fix $a>0$ and define
\begin{equation}
 \eta_j=4^{-j}\binom{2j}{j},\qquad \omega_j=(2j+1)\eta_j,
 \qquad d_j=\frac2{\sqrt{\omega_j}},
\end{equation}
\begin{equation}\label{eq:oscillatorbasis}
 \chi_j(u)=a^{3/4}\pi^{-1/4}d_j\,u e^{-au^2/2}L_j^{1/2}(au^2),\qquad u>0.
\end{equation}
These real functions form an orthonormal basis of $L^2(\R_+)$ and satisfy $H_a\chi_j=(4j+3)\chi_j$. They vanish at the boundary. In this appendix $d_j$ denotes the normalization in~\eqref{eq:oscillatorbasis}, not the reciprocal sequence in Appendix~\ref{app:comparator}.

\subsection{Current representation and an exact angular recurrence}
For $k=0,1$, put
\begin{equation}
 M_{k,j}(t)=\int_0^\infty u^k\chi_j(u)e^{-itu^2}\,du.
\end{equation}
Writing $\sin(u^2-v^2)/(u-v)=(u+v)\int_0^1\cos[t(u^2-v^2)]dt$ gives
\begin{equation}\label{eq:currentmatrix}
 B_{ij}=-\frac1\pi\Re\int_0^1\left(\overline{M_{0,i}(t)}M_{1,j}(t)
                  +\overline{M_{1,i}(t)}M_{0,j}(t)\right)dt.
\end{equation}
The integrals are absolutely convergent for these Gaussian-polynomial functions. If $z=a/2+it$, $r=1-a/z$, and $c_j=a^{3/4}\pi^{-1/4}d_j$, the Laguerre generating function gives
\begin{equation}
 M_{0,j}=\frac{c_j}{2z}\sum_{k=0}^j\eta_k r^{j-k},\qquad
 M_{1,j}=\frac{c_j\sqrt\pi}{4z^{3/2}}\omega_j r^j.
\end{equation}
The branch of $z^{3/2}$ is the one continuous in the right half-plane. With $A=\arctan(2/a)$ define, for every integer $n$,
\begin{equation}
 J_n=\int_0^A\sqrt{\cos t}\cos((2n+1/2)t)\,dt.
\end{equation}
Substitution in~\eqref{eq:currentmatrix} yields the exact real matrix
\begin{align}\label{eq:actionmatrix}
 B_{ij}=-\frac{d_id_j}{2\sqrt2\pi}\bigg[&\omega_j\sum_{r=0}^i\eta_{i-r}(-1)^{r+j}J_{j-r}
                    +\omega_i\sum_{r=0}^j\eta_{j-r}(-1)^{r+i}J_{i-r}\bigg].
\end{align}
Let $c=\cos A$. Direct integration and one differentiated trigonometric product give
\begin{align}
 J_0&=\frac{\sqrt{c(1-c)}+\arcsin\sqrt{1-c}}{\sqrt2},\label{eq:Jseed}\\
 (2n+1)J_n+(2n-2)J_{n-1}
 &=2c^{3/2}\sin((2n-1/2)A).\label{eq:Jrecurrence}
\end{align}
Use~\eqref{eq:Jrecurrence} forward for $n\ge1$ and backward for $n\le0$. At $a=12$, $\cos(2A)=35/37$ and $\sin(2A)=12/37$. The sine/cosine sequence therefore advances by an exactly rational rotation of norm one; rounding error can be accumulated explicitly rather than inferred from a floating recurrence. The seed uses outward square roots and convergent elementary series. The supplied routines also enclose $\pi$ and inverse trigonometric functions by rational series.

\subsection{Finite input, arbitrarily many certified output rows}
For a finite column $f=\sum_{j=0}^{L-1}v_j\chi_j$, put $w_j=d_jv_j$. The two terms in~\eqref{eq:actionmatrix} can be organized as convolutions:
\begin{align}
 q_r&=(-1)^r\sum_{j=0}^{L-1}(-1)^jw_j\omega_jJ_{j-r},
 &T_i&=\sum_{r=0}^i\eta_{i-r}q_r,\nonumber\\
 t_r&=(-1)^r\sum_{j=r}^{L-1}w_j\eta_{j-r},
 &S_i&=\omega_i(-1)^i\sum_{r=0}^{L-1}t_rJ_{i-r},\label{eq:convolutions}\\
 \ip{\chi_i}{Bf}&=-\frac{d_i}{2\sqrt2\pi}(T_i+S_i).\nonumber
\end{align}
All input coefficients are integer dyadics. Each accepted convolution uses exact signed-integer polynomial multiplication with sufficient carry separation, followed by outward interval propagation; no FFT output is accepted as exact arithmetic. The optional GNU GMP backend and the Python-integer fallback implement the same integer product. Floating linear algebra is used only to propose the input columns. The streaming implementation changes storage, not the recurrence or its interval semantics.

For the high-budget witness the action is evaluated through $M=4194304$ rows for each of the two input columns. The tail beyond $M$ is not dropped: it enters the weighted residual through~\eqref{eq:tail}, using the spectral polynomial bound or its leading-mode-refined version in Appendix~\ref{app:spectral}. The input support $L$ and output count $M$ are different parameters. A large $M$ is evidence only through the stated residual inequality, not by itself a continuum-convergence argument.

\subsection{Exact normalization and spatial moments}
In the phase convention of~\eqref{eq:oscillatorbasis}, the $u^2$ form has matrix
\begin{equation}\label{eq:Ematrix}
 (u^2)_{jk}=\frac{4j+3}{2a}\delta_{jk}
 -\frac{\sqrt{(2j+2)(2j+3)}}{2a}\delta_{k,j+1}
 -\frac{\sqrt{(2k+2)(2k+3)}}{2a}\delta_{j,k+1}.
\end{equation}
The other moment is $q^2=a(H_a-au^2)$. On finite columns, all $H_a$ matrix elements are rational and all $u^2$ entries have outward square-root enclosures. If $F_0$ is a matrix of linearly independent columns and $G=F_0^*F_0$, the occupied quantity for any form $K_0$ is
\begin{equation}
 \Tr(K_0F_0G^{-1}F_0^*)=\Tr(G^{-1}F_0^*K_0F_0).
\end{equation}
This formula, rather than an approximate orthogonality assumption, is used for backflow and both moments. For the two-column witness, $G^{-1}$ is computed exactly. The self-adjoint cross-action intervals must overlap before acceptance.

Zero extension of a finite combination of~\eqref{eq:oscillatorbasis} lies in $H^1(\R)$ because its boundary value is zero. Its derivative need not vanish at zero, so $H^2(\R)$ is not asserted. For real midpoint orbitals, the symmetrized $q$--$u$ expectation vanishes by integration by parts. Since $q(\tau)=q+2\tau u$, this proves~\eqref{eq:windowmoment} with no assumption of compact spatial support.

\section{Residual bounds, occupation, and the resource comparison}\label{app:spectral}
All spectral bounds here concern the continuum operators. The evaluated finite coefficients enter only through Rayleigh quotients, variance bounds, and positive-compression tests. We use the inherited constants $b,C,\ell,d$ from~\eqref{eq:inputs} and the indexed ceilings $u_2,u_3$ from~\eqref{eq:indexed}.

\subsection{Top-mode residual and the first linear branch}
Let $g$ be a normalized trial for a bounded self-adjoint operator $T$, with Rayleigh quotient $\vartheta$ and variance $v\ge\norm{(T-\vartheta)g}^2$. If all spectrum except the largest eigenvalue $\lambda$ lies below $s<\vartheta$, spectral calculus gives $(T-\lambda)(T-s)\ge0$ and hence
\begin{equation}\label{eq:Temple}
 \vartheta\le\lambda\le\vartheta+\frac{v}{\vartheta-s}.
\end{equation}
For outward intervals $[\vartheta_L,\vartheta_U]$, use $\vartheta_U+v/(\vartheta_L-s)$ as the upper endpoint. These are classical Temple-type bounds; Ref.~\cite{Zhu2013} discusses the underlying residual and angle estimates.

To bound the second eigenvalue of $T_t=(H+t)^{-1/2}B(H+t)^{-1/2}$, remove the leading positive eigenmode of $B$. The remaining positive part has norm at most its trace, which is at most $C-\ell=d$. Congruence and $(H+t)^{-1}\le(3+t)^{-1}I$ give
\begin{equation}
 \lambda_2(T_t)\le\frac d{3+t}.
\end{equation}
The physical action and tail of Section~\ref{sec:certification} provide $\vartheta_L,\vartheta_U,v$. Thus~\eqref{eq:Temple} gives the accepted rational $\mu$, proving~\eqref{eq:formupper}.

For efficiency take $t=0$, $T_0=H^{-1/2}BH^{-1/2}$. The Rayleigh lower endpoint is well above $d/3$, proving that its leading eigenvalue $\rho$ is simple. If $g_*$ is its normalized eigenvector, the same spectral gap gives
\begin{equation}
 1-|\ip g{g_*}|^2\le\frac{v}{(\vartheta_L-d/3)^2}=:\eta.
\end{equation}
Since $0\le H^{-1}\le I/3$, the pure-state expectation bound implies
\begin{equation}
 \left|\ip{g_*}{H^{-1}g_*}-\ip g{H^{-1}g}\right|\le\frac{\sqrt\eta}{3}.
\end{equation}
For an unnormalized physical input $f$, with $N_f=\norm f^2$ and $R_f=\ip f{Hf}$, the trial expectation is exactly $N_f/R_f$. Inverting the resulting strictly positive interval encloses
\begin{equation}
 R_{\mathrm{sat}}=\frac1{\ip{g_*}{H^{-1}g_*}},\qquad
 f_{\mathrm{sat}}=\frac{H^{-1/2}g_*}{\sqrt{\ip{g_*}{H^{-1}g_*}}}.
\end{equation}
This yields~\eqref{eq:rho}--\eqref{eq:Rsat}. Equality in $B\le\rho H$ restricts a Pauli density to this one-dimensional physical mode. Its occupation can range from zero to one, proving~\eqref{eq:linear}; beyond that cost, equality is impossible. This does not assert a derivative discontinuity at saturation.

\subsection{The low-budget fixed-sector envelope}
For each of the four low-budget pairs $(\mu,t)$, the accepted inequalities include $d-3\mu<0$ and a positive trial for $A=B-\mu H$. Therefore $A$ has exactly one positive eigenvalue. For a fixed integer $N\ge2$, Ky Fan's variational principle and $H\ge3I$ give
\begin{align}
 \sum_{j=1}^N\lambda_j(A)
 &\le\mu t+\sum_{j=2}^N\lambda_j(B_+)-3\mu(N-1)\nonumber\\
 &\le\mu t+d-3\mu(N-1).
\end{align}
Adding $\mu R$ proves~\eqref{eq:fixedupper}. The single $d$ is the bound on a \emph{sum} of residual positive eigenvalues, not a repeated bound to be added $N-1$ times.

At the five costs $6,12,20,25,30$, explicit normalized one-particle states have cost no larger than the named node and certified backflow lower values. Mixing adjacent states gives a feasible piecewise-affine lower function $L(R)\le C_1(R)$. Let $U_2(R)$ be the minimum of the four affine $N=2$ bounds from~\eqref{eq:fixedupper}. Partition $[10,30]$ at every node of $L$ and at every switch of $U_2$. On each resulting interval $L-U_2$ is affine, so its minimum occurs at an endpoint. The archived rational certificate uses ten rational partition nodes, including all pairwise intersections of the upper lines in the interval (even inactive ones), and proves
\begin{equation}
 \min_{10\le R\le30}(L(R)-U_2(R))\ge0.000023249657352383.
\end{equation}
Lean verifies this concrete scalar-envelope comparison on every real $R\in[10,30]$, including the exact native minimum at $R=30$; the capacity interpretation remains conditional on the native feasible and upper bounds. This is the whole-interval proof of~\eqref{eq:lowgap}. The $N$-sector upper line is no larger for $N\ge2$, giving the stated extension wherever that sector is feasible. The portable arithmetic check supplied with this draft repeats this finite consequence from the archived exact lines; it is not a substitute for the physical-action certificates that established those lines.

\subsection{A leading-mode-aware residual for the second mode}
The global polynomial bound~\eqref{eq:fullspectrum} is valid but can be wasteful on a second orbital of small positive expectation. Let $P_1$ be the leading ordinary eigenspace. It is one-dimensional because $\ell>u_2$. If a normalized vector $x$ has Rayleigh quotient $r>u_2$, then $B\le bP_1+u_2(I-P_1)$ gives
\begin{equation}
 1-\ip x{P_1x}\le\delta^2:=\frac{b-r}{b-u_2},\qquad
 \ip f{P_1f}\le\bigl(|\ip x f|+\delta\norm f\bigr)^2.
\end{equation}
Spectral calculus on $[-1,u_2]$, with the leading eigenvalue bounded separately, yields
\begin{equation}\label{eq:improvednorm}
 B^2\le(u_2-1)B+u_2I+(b+1)(b-u_2)P_1.
\end{equation}
The top-mode overlap is bounded by the preceding inequality, using exact cross-Gram data and outward roots. The checker takes the smaller of this full-norm allowance and~\eqref{eq:fullspectrum}. Omitting $P_1$ would be invalid on the leading eigenvector; the supplied adverse test rejects that shortcut.

For the second physical column $f_2$ choose a separate positive shift $z$, form its trial for $T_z$, and enclose its Rayleigh quotient and variance by $[\vartheta_L,\vartheta_U]$ and $v$, including the weighted infinite tail. We have
\begin{equation}
 \lambda_3(T_z)\le\alpha:=\frac{u_3}{3+z},\qquad
 \lambda_1(T_z)\ge L_1:=\frac{\ip{f_1}{Bf_1}_{\rm lower}}{\ip{f_1}{Hf_1}+z\norm{f_1}^2}.
\end{equation}
Set $\beta=(L_1+\vartheta_U)/2$. The certified conditions are
\begin{equation}\label{eq:isolation}
 \alpha<\vartheta_L\le\vartheta_U<\beta<L_1,\qquad
 v<(\vartheta_L-\alpha)(\beta-\vartheta_U).
\end{equation}
There is at most one eigenvalue in $(\alpha,\beta)$, since the first lies above and the third below. If there were none, the expectation of $(T_z-\alpha)(T_z-\beta)\ge0$ would contradict~\eqref{eq:isolation}. The interior Kato--Temple estimate therefore encloses precisely the second eigenvalue and gives
\begin{equation}
 \lambda_2(T_z)\le\vartheta_U+\frac{v}{\vartheta_L-\alpha}=: \mu_2.
\end{equation}
When $\mu_2\le\mu$, the quadratic-form congruence between $T_z-\mu I$ and $B-\mu(H+z)$ bounds the positive index of the latter by one. Hence $\lambda_2(B-\mu H)\le\mu z$. This is an inertia statement for the form domain, not a claim that a finite numerical eigenvector carries a certified eigenvalue index.

\subsection{Two positive modes and their own resource}
Let $F_0=(f_1,f_2)$ be the dyadic input columns. The exact Gram $G=F_0^*F_0$ is positive. A strictly positive outward Gershgorin lower bound on $F_0^*AF_0$, divided by an upper bound on $\norm G$, proves the min--max lower bound~\eqref{eq:A2}. Independently,
\begin{equation}
 \lambda_3(A)\le u_3-3\mu<0
\end{equation}
proves~\eqref{eq:A3}. Since $A$ has compact resolvent and is bounded above, it has exactly two positive eigenvalues and no zero eigenvalue. Over Pauli densities of finite form cost, filling those two modes uniquely maximizes $\Tr(A\gamma)$.

The two residual bounds give $\Tr A_+\le\mu(t+z)$, proving~\eqref{eq:twoF}. At the exact positive projector's cost $R_*=\Tr(HP_+)$, weak duality is saturated by $P_+$. A one-particle state has penalized expectation at most $\lambda_1(A)$, so
\begin{equation}
 F(R_*)-C_1(R_*)\ge\lambda_2(A).
\end{equation}
If $L_A$ is the certified expectation of $A$ in the normalized trial pair, then $\Tr A_+\ge L_A$ and $\Tr(BP_+)\le C$, giving
\begin{equation}
 10\le R_*\le\frac{C-L_A}{\mu},\qquad
 L_A=\Tr(BF_0G^{-1}F_0^*)_{\rm lower}-\mu\Tr(HF_0G^{-1}F_0^*).
\end{equation}
The upper endpoint in~\eqref{eq:Rstar} follows by exact rational arithmetic. The low-budget ordering excludes $10\le R_*\le30$, so $R_*>30$. The trial's cost, the cap $204$, and $R_*$ are three different quantities.

\section{Certificate register and reproducibility boundary}\label{app:register}
The scientific dependencies are organized by claim below. Paths are relative to the supplied package; the unchanged cumulative archive provides the full native dependency closure. The longer path and acceptance histories remain in \texttt{support/CLAIM\_EVIDENCE\_MAP.md} and \texttt{verification/}. The following register fixes the numerical inputs without treating historical review stages as the organization of the science.

\begin{center}\small
\begin{tabular}{>{\raggedright\arraybackslash}p{0.23\textwidth}>{\raggedright\arraybackslash}p{0.22\textwidth}>{\raggedright\arraybackslash}p{0.47\textwidth}}
\toprule
Claim & Analytic dependence & Native result / entry point\\
\midrule
Finite capacity and band modes & Appendices A, B.1 & \texttt{evidence/native\_text/DRE1/REPORT.md}; \texttt{DRE2/REPORT.md}, \texttt{DRE3/REPORT.md}, \texttt{DRE4/REPORT.md} in the same tree\\
Capacity enclosure & Appendix C & \texttt{evidence/DRE7/results/target\_certificate.json}; \texttt{evidence/DRE9/results/ordinary3\_certificate.json}\\
Low-budget ordering & Appendices B.2, D, E.2 & \texttt{evidence/DRE11/results/CONSEQUENCES.json}, with the four resource certificates in that directory\\
Budget-$204$ state and upper bounds & Appendices C--E & \texttt{evidence/DRE12/results/two\_mode\_R204.json}; \texttt{CONSEQUENCES.json} in the same directory\\
Exactly two positive modes & Appendices C, E.3--E.4 & The preceding certificate and \texttt{ordinary\_eigen\_envelope.json} in that results directory\\
Scoped formal results & Section~\ref{sec:verification} & \texttt{verification/LEAN\_BASELINE/}; \texttt{verification/LEAN\_LOW\_GAP/}\\
\bottomrule
\end{tabular}
\end{center}

The high-budget certificate uses $120$-bit outward arithmetic, $48$-bit dyadic input coefficients, $a=12$, two input columns padded to $131072$ coefficients, and $4194304$ evaluated output rows per column. Its exact common penalty and first shift are
\begin{equation}\label{eq:exactpenalty}
 \mu=\frac{1995074137942962968513917022803}{664613997892457936451903530140172288},
 \qquad t=\frac{53423911080491}{4294967296}.
\end{equation}
The exact resource of the Gram-normalized pair is
\begin{equation}
 R_{\rm trial}=\frac{79791875445694031684003062289142692293738499203481120681209}
 {392318856366795906391210304597584166337235654033121921445}.
\end{equation}
The second-mode shifts $z=16,20,24,28,40$ all pass the eigenvalue-isolation test. The first, $z=16$, fails the common-penalty test $\mu_2\le\mu$; the other four pass. The best accepted all-sector bound uses $z=20$. A failed sharper candidate is not substituted for an accepted bound. The witness file's SHA-256 is
\begin{center}\ttfamily\small
914b75be148746fc955c4bc8421edaa04c64ce878258d0a69251df567ca70448.
\end{center}
All displayed decimal endpoints are directed enclosures; some consequence statements deliberately use a slightly more conservative rounded combination than the underlying exact fraction.

The low-budget action certificates use $32768$-coefficient one-particle columns. Their evaluated output counts are $131072$, $262144$, $262144$, and $524288$ at budgets $12,20,25,30$, respectively. The efficiency certificate uses an $8192$-coefficient column and $131072$ output rows. Their physical rows are recomputed from the input columns and the recurrence, not accepted from saved action arrays. The whole-interval ordering additionally uses the earlier cost-below-$6$ witness.

The ordinary capacity and indexed eigenvalue upper bounds share the physical majorant of Appendix~\ref{app:comparator}. Replaying an indexed certificate does not independently prove the analytic majorant, but it does regenerate its scalar and physical Gram data and check the dyadic finite witnesses. The ordinary lower endpoint is from a separately certified three-orbital state. The corrected-capacity branch and its much narrower enclosure are preserved in the deferred-findings note; they are not substituted for ordinary positive-momentum capacity.

There are three levels of reproducibility. A small exact-arithmetic check recomputes the displayed numerical consequences and verifies selected hashes. The native resource replay regenerates the majorant and large physical actions, followed by arithmetic, rejection, and finite-model controls. The continuum proofs themselves remain written analytic arguments. The package records the completed scope of the publication-preparation run separately from archived successful runs. The independent finite-model tests originated in an earlier internal blind review and do not constitute a new blind review of the high-budget theorem. Neither execution level is a Lean kernel verification.

For local use, compile the editable main file with \texttt{latexmk -pdf c112\_manuscript.tex}. The package README supplies a safe extraction/replay command and dependency notes. A persistent public archive, release licensing for the research code and data, and an external scientific review remain publication tasks. Comparison manuscripts have a separate source/version index and retain their original rights notices.

\clearpage
\subsection{Full reported endpoints behind the rounded displays}\label{app:endpoints}
These are the reported outward decimals used in the original certificates and their consequences, not estimates of exact optima. The rational certificate files remain authoritative for replay. Values in the abstract and main numerical displays are weakened only by outward rounding; the constants in the proofs are not replaced by the rounded display values. In particular, the free-propagation window bound is evaluated with the native interval arithmetic before the separate moment endpoints are rounded for this register. Adding the separately rounded upper moments can differ in the last reported digit.

\begin{center}\small
\begin{tabular}{lrr}
\toprule
Quantity & Lower endpoint & Upper endpoint\\
\midrule
$\CF^+$ & 0.038609879080339 & 0.038743417907975\\
$\cbm$ (inherited enclosure) & 0.038449968177568 & 0.038570734703968\\
$\bflow_2$ (regular unrestricted pair) & 0.038572944713817 & ---\\
$E$ (that unrestricted pair) & --- & 420.103510106707715\\
$Q$ (that unrestricted pair) & --- & 7448.520169611257278\\
$\rho$ & 0.003641519703349535 & 0.003642953877253560\\
$R_{\rm sat}$ & 5.731887710147808558 & 6.209213916719573812\\
$C_1-C_2$ on $[10,30]$ & 0.000023249657352383 & ---\\
$C_2(204)-C_1(204)$ & 0.000002907331201362 & ---\\
$\lambda_2(B-\mu H)$ & 0.000025469458653924 & ---\\
$\lambda_3(B-\mu H)$ & --- & $-0.000004393440005824$\\
$R_*$ & $>30$ & 466.189897200398043574\\
$\Tr(HWW^*)$ & --- & 203.385267240617025657\\
$E$ (budget-$204$ pair) & --- & 11.439894248134329837\\
$Q(0)$ (budget-$204$ pair) & --- & 793.278435156060811401\\
$\max_{|\tau|\le1}Q(\tau)$ (same pair) & --- & 839.038012148598130748\\
\bottomrule
\end{tabular}
\end{center}

\begin{center}\small
\begin{tabular}{rcrr}
\toprule
Budget $R$ & Occupied orbitals & Feasible backflow lower & All-sector $F(R)$ upper\\
\midrule
12 & 1 & 0.030283990473126967 & 0.030306729529459622\\
20 & 1 & 0.033415952969453618 & 0.033435610114671132\\
25 & 1 & 0.034382031100628272 & 0.034406883085158469\\
30 & 1 & 0.035035620618946499 & 0.035051832193679122\\
204 & 2 & 0.037954516798117140 & 0.038011646545408542\\
\bottomrule
\end{tabular}
\end{center}
The separate fixed-one upper endpoint at $R=204$ is
\[
 C_1(204)\le0.037951609466915778.
\]
The all-sector bound, the fixed-sector bound and the feasible value are distinct. Their exact arithmetic comparison gives the gap and guaranteed fraction stated in Theorem~\ref{thm:reversal}; no optimizer or sector identity at $R=204$ is inferred.

\begin{figure}[htbp]
\centering
\includegraphics[width=0.98\textwidth]{figures/certificate_layers.pdf}
\caption{The evidence layers used by this manuscript. The numerical consequences depend on the native certificates, which in turn depend on written continuum premises. Successful replay does not turn the analytic layer into a formal proof.}
\label{fig:evidencelayers}
\end{figure}

\clearpage
\bibliographystyle{unsrt}
\bibliography{references}
\end{document}